\documentclass[11pt,oneside]{amsart}

\usepackage[letterpaper,margin=1.125in,headheight=14pt]{geometry}
\usepackage{microtype}
\usepackage[T1]{fontenc}
\usepackage{XCharter}
\usepackage{mathtools}
\usepackage[charter]{newtxmath}
\usepackage{mathrsfs}
\usepackage{titlesec}
\titleformat{\section}{\normalfont\Large\bfseries}{\thesection}{0.75em}{}
\titleformat{\subsection}{\normalfont\large\bfseries}{\thesubsection}{0.75em}{}
\titlespacing*{\section}{0pt}{18pt plus 4pt minus 2pt}{8pt}
\titlespacing*{\subsection}{0pt}{12pt plus 3pt minus 2pt}{5pt}

\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{needspace}
\setlist{topsep=4pt,itemsep=3pt,parsep=2pt}
\usepackage{xcolor}
\definecolor{linkblue}{HTML}{315A78}
\usepackage[colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue]{hyperref}
\usepackage{bookmark}
\usepackage[nameinlink,noabbrev]{cleveref}

\newtheoremstyle{breakplain}{8pt}{8pt}{\itshape}{}{\bfseries}{.}{\newline}{}
\newtheoremstyle{breakdefinition}{8pt}{8pt}{\normalfont}{}{\bfseries}{.}{\newline}{}
\theoremstyle{breakplain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\newtheorem{main}{Theorem}

\theoremstyle{breakdefinition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\C}{\mathbb{C}}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\cS}{\mathcal{S}}
\newcommand{\cT}{\mathcal{T}}
\newcommand{\cA}{\mathcal{A}}

\newcommand{\cK}{\mathcal{K}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cQ}{\mathcal{Q}}

\newcommand{\BH}{B(H)}
\newcommand{\omin}{\otimes_{\min}}
\newcommand{\omax}{\otimes_{\max}}
\newcommand{\oc}{\otimes_c}
\newcommand{\SG}{\cS_G}
\newcommand{\SGd}{\cS_G^d}
\DeclareMathOperator{\Cl}{Cl}
\DeclareMathOperator{\Cay}{Cay}
\DeclareMathOperator{\id}{id}
\DeclareMathOperator{\Span}{span}

\newcommand{\WEP}{\mathrm{WEP}}
\newcommand{\RC}{\mathrm{RC}}
\newcommand{\Nuc}{\mathrm{Nuc}}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\ran}{ran}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\UCP}{UCP}

\begin{document}
\title[The regular pentagonal system and the Smith--Ward problem]
{The regular pentagonal system and the Smith--Ward problem}
\author[Qiu]{Shengwei Qiu}
\address{Department of Mathematics, Purdue University,
West Lafayette, IN 47907, USA}
\email{qiu221@purdue.edu}
\author[Sinclair]{Thomas Sinclair}
\address{Department of Mathematics, Purdue University,
West Lafayette, IN 47907, USA}
\email{tsincla@purdue.edu}
\date{\today}

\begin{abstract}
The three-dimensional function system of the regular pentagon fails the
lifting property, giving a counterexample to the operator-system
formulation of the Smith--Ward problem with C$^*$-envelope $\C^5$.
We construct unital $k$-positive maps from this fixed system into
matrix algebras where distance from every ucp map is bounded below
independently of $k$. 

We also prove that every regular polygon system with at least five
vertices detects nuclearity, while its dual characterizes the weak
expectation property. These tensor-product characterizations follow
from a graph dichotomy: a graph operator system and its dual are
C$^*$-nuclear when the graph is $2$-chordal; otherwise they detect
nuclearity and WEP, respectively.
\end{abstract}
\maketitle
\raggedbottom

\section{Introduction}

Let $\mu_n$ be the $n$-th roots of unity, and let $z$ be the coordinate
function on $\mu_n$. The operator system
\[
\cP_n=\Span\{1,z,\bar z\}\subseteq C(\mu_n)\cong\C^n
\]
is the complex affine function system of the regular $n$-gon, with its
inherited matrix ordering. The transition from the square to the pentagon
changes its lifting and tensor-product properties without changing its
dimension.

\begin{main}[Polygonal test systems; Theorem~\ref{thm:3dim}]\label{thm:thmA}
The system $\cP_5$ fails the lifting property and has C$^*$-envelope
$\C^5$. For every $n\ge5$ and every unital C$^*$-algebra $A$,
\begin{align*}
\cP_n\omin A=\cP_n\omax A
&\quad\Longleftrightarrow\quad A\text{ is nuclear},\\
\cP_n^d\omin A=\cP_n^d\omax A
&\quad\Longleftrightarrow\quad A\text{ has the WEP}.
\end{align*}
For $n=3,4$, both $\cP_n$ and $\cP_n^d$ are C$^*$-nuclear.
\end{main}

Kavruk proved that the Smith--Ward problem has an affirmative answer
if and only if every three-dimensional operator system has the lifting
property \cite[Thm.~11.5]{Kav14}. Scherer obtained a negative answer
\cite{Scherer} based on work of Harris \cite{Harris-4d} on four-dimensional systems, and Harris subsequently constructed further
counterexamples and a three-dimensional nuclearity detector \cite{Harris}.
Theorem~\ref{thm:thmA} gives a counterexample within a finite-dimensional
commutative C$^*$-algebra. It also supplies a three-dimensional nuclearity
detector whose dual characterizes WEP. These dimensions are minimal:
every operator system of dimension at most two is completely order
isomorphic to $\C$ or $\C^2$ \cite[Prop.~6.13]{Kav14}.

We give an independent quantitative construction of the pentagon's
lifting obstruction.

\begin{main}[Uniform pentagon separation; Theorem~\ref{thm:uniformgap}]\label{thm:thmB}
There are a constant $c_0>0$, integers $n_k\to\infty$, and unital
$2k$-positive maps $\phi_k:\cP_5\to M_{n_k}$ such that
\[
\inf_{\psi\in\UCP(\cP_5,M_{n_k})}
\|\phi_k(z)-\psi(z)\|\ge c_0\qquad(k\ge1).
\]
The maps are $k$-contractive.
\end{main}

Starting with the malnormal matrices of Mulcahy and the second author \cite{MS},
we specify the maps by a cyclic block frame and support projections.
A trace-norm stability estimate, followed by an application of the Powers--St\o rmer inequality, converts the commutator gap into a lower bound independent of the target dimension. 
The proof gives an explicit bound in terms of the malnormality constant. The maps pass arbitrarily high finite-level positivity tests while remaining uniformly separated from ucp maps; they therefore witness failure of CP-stability. Their product-quotient class and block-diagonal representation give nonliftable ucp maps into $\prod_kM_{n_k}/\bigoplus_kM_{n_k}$ and the Calkin algebra.

The tensor-product assertions in Theorem~\ref{thm:thmA} come from a
general graph dichotomy. For an operator system $X$, write
\[
\Cl(X)=\{A\text{ unital C}^*\text{-algebra}:X\omin A=X\omax A\},
\]
where equality means that the canonical identity is a complete order
isomorphism. Write $\Nuc$ and $\WEP$ for the classes of nuclear and
WEP unital C$^*$-algebras. Thus $X$ detects nuclearity when
$\Cl(X)=\Nuc$, and characterizes WEP when $\Cl(X)=\WEP$.

For a finite simple graph $G$ on $n$ vertices, adjoin the diagonal to
its symmetric edge relation and put
\[
\cS_G=\Span\{E_{ij}:(i,j)\in E(G)\}\subseteq M_n,
\qquad
J_G=\Span\{E_{ij}:(i,j)\notin E(G)\}.
\]
Its dual is completely order isomorphic to $M_n/J_G$, with compatible
order units. Dor-On and Russell proved that $\cS_G$ is C$^*$-nuclear
exactly when $G$ is $2$-chordal \cite{DR}, extending the chordal case
of \cite{KPTT1}. We retain the coefficient algebra in their obstruction
arguments and determine the tensor-equality classes on both sides of
duality.

\begin{main}[Graph dichotomy; Theorem~\ref{thm:nuclearity}]\label{thm:thmc}
If $G$ is $2$-chordal, then $\cS_G$ and $\cS_G^d$ are C$^*$-nuclear.
Otherwise,
\[
\Cl(\cS_G)=\Nuc,\qquad \Cl(\cS_G^d)=\WEP.
\]
\end{main}

The WEP assertion uses relative positive completion and Kavruk's tight
Riesz interpolation theorem. A commutant-extension argument then gives
nuclearity detection. Consequently $\cS_G$ has LP exactly when $G$
is $2$-chordal; equivalently, its dual is exact, or every ambiently
completable $G$-partial matrix over the Calkin algebra has a positive
completion over the Calkin algebra itself.

The connection to polygons is Cayley transference
(Theorem~\ref{thm:transference}). For a finite group $\Gamma$ and a
symmetric subset $C\subseteq\Gamma\setminus\{e\}$, the group
system $\Span\{\lambda_c:c\in C\cup\{e\}\}$ is a ucp retract of
the Cayley graph system, and the graph system is a ucp retract of a
matrix amplification of the group system. Their tensor-equality
classes, and those of their duals, therefore agree. Applying this to
$\Gamma=\Z_n$ and $C=\{\pm1\}$ proves Theorem~\ref{thm:thmA}.

Section~\ref{sec:prelim} collects the background. We prove the
quantitative pentagon theorem in Section~\ref{sec:uniformgap}, the
graph dichotomy in Section~\ref{sec:dictionary}, and Cayley transference
and the polygon consequences in Section~\ref{sec:transference}.

\subsection*{Acknowledgments}
The second author thanks Roy Araiza, Adam Dor-On, Matthew Kennedy, Larissa Kroell, and Travis Russell for many stimulating conversations on approximation properties of operator systems and the Smith--Ward problem as part of the AIM SQuaRE workshop ``Approximation properties for operator systems and matrix convex sets.''  
The authors would like to thank Adam Dor-On, Sam Harris, and Vern Paulsen for helpful comments and suggestions.

\subsection*{Use of AI tools}
The authors selected the problems, provided the relevant literature, and directed an extensive exploration of the Smith--Ward problem with Claude Opus 5.5. Within that exploration, the proofs of Theorems~\ref{thm:thmA} and~\ref{thm:thmc}, the Cayley transference theorem, and the lifting and Calkin-completion results were generated by Claude Opus 5.5. The argument was reorganized and redrafted with the assistance of ChatGPT-6 Astra. Additional prompting of ChatGPT-6 Astra produced the construction in Theorem~\ref{thm:thmB}. ChatGPT-6 Astra was then prompted to formalize the construction detailed in Theorem~\ref{thm:thmB} in Lean, assuming only the existence of a sequence of malnormal matrices with rank tending to infinity. During the formalization process, several simplifications of the original construction were found, which are incorporated into this manuscript. Sustained dialog with ChatGPT-6 Astra was used to improve the exposition and distill general principles. 

The final AI-drafted manuscript was verified and edited for content and clarity by the authors. The authors take full responsibility for the accuracy of the results.

\section{Preliminaries}\label{sec:prelim}

\subsection{Operator systems and their tensor products}
We will make use of the theory of operator system tensor products as developed by Kavruk, Paulsen, Todorov, and Tomforde \cite{KPTT1}. The systems denoted by $X$ and $Y$ are finite-dimensional unless stated otherwise; tensor partners may be arbitrary operator systems. Throughout, $A$ denotes a unital C$^*$-algebra. We recall:
\begin{enumerate}[label=(P\arabic*)]

\item\label{P:inj} $\min$ is injective \cite{KPTT1}.

\item\label{P:assoc} $\max$ is associative and symmetric, and $M_m\omin Y=M_m\omax Y=M_m(Y)$ for every operator system $Y$ \cite{KPTT1}. Consequently $M_m(X)\otimes_\alpha A=M_m(X\otimes_\alpha A)$ for $\alpha\in\{\min,\max\}$, and $M_m(X\otimes_\alpha A)=X\otimes_\alpha M_m(A)$.

\item\label{P:cuniv} For a unital C$^*$-algebra $A$, $X\oc A=X\omax A$, and $X\oc A\subseteq C^*_u(X)\omax A$ completely order isomorphically \cite[\S6]{KPTT1}.

\item\label{P:functorial} If $\varphi:X_1\to X_2$ and $\psi:Y_1\to Y_2$ are completely positive (not necessarily unital), then $\varphi\otimes\psi$ is completely positive for both $\min$ and $\max$. 

For $\min$ this follows from the definition via cp maps into matrix algebras. For $\max$, $\varphi\otimes\psi$ maps the generators $\alpha(P\otimes Q)\alpha^*$ to elements of the same form, and $(\varphi\otimes\psi)(e\otimes e)\le\|\varphi(e)\|\|\psi(e)\|\,e\otimes e$, so the Archimedean closure is preserved.

\item If $X\subseteq Y$ is a unital inclusion, then $Y^d\to X^d$ is a complete quotient of the operator system $Y^d$ \cite{FP}.
\end{enumerate}

\begin{lemma}[Retractions, amplification, and duality]\label{lem:retract}\label{lem:ampl}\label{lem:dualretract}
Let $X,Y$ be finite-dimensional operator systems.
\begin{enumerate}[label=(\roman*)]
\item If $X$ is a cp retract of $Y$, then $\Cl(Y)\subseteq\Cl(X)$.
The dual maps make $X^d$ a cp retract of $Y^d$, so also
$\Cl(Y^d)\subseteq\Cl(X^d)$.
\item For every $m\ge1$, $\Cl(M_m(X))=\Cl(X)$ and
$\Cl(M_m(X)^d)=\Cl(X^d)$.
\end{enumerate}
\end{lemma}
\begin{proof}
If $\psi\varphi=\id_X$ with $\varphi:X\to Y$ and $\psi:Y\to X$ cp,
functoriality shows that, for $A\in\Cl(Y)$, the composition
\[
X\omin A\xrightarrow{\varphi\otimes\id}Y\omin A
\xrightarrow{=}Y\omax A\xrightarrow{\psi\otimes\id}X\omax A
\]
is cp and equals the identity. The dual maps satisfy
$\varphi^d\psi^d=\id_{X^d}$, giving the dual assertion.

Amplification preserves tensor equality; the converse
follows from the ucp retraction of $M_m(X)$ onto $X$ given by normalized
matrix trace. Finite-dimensional duality \cite{FP} and nuclearity of
$M_m$ give
\[
M_m(X)^d\cong M_m^d\omax X^d\cong M_m(X^d)
\]
as matrix-ordered spaces, proving the last assertion.
\end{proof}

\begin{remark}[Order units]\label{rem:unit}
The class $\Cl(X)$ depends only on the matrix ordering. If $e,e'$ are
Archimedean matrix order units, then $e\le Ce'$ and $e'\le Ce$ for
some $C>0$. The Archimedean closures defining $\max$ are therefore
unchanged, while the cp maps defining $\min$ do not depend on the unit.
We may consequently use any faithful positive functional as the order
unit of a dual system.
\end{remark}

\subsection{Lifting property, exactness, and WEP}
A finite-dimensional operator system $X$ has the \emph{lifting property} (LP) if every ucp map $X\to B/I$ into a quotient C$^*$-algebra lifts to a ucp map $X\to B$. By \cite[Prop.~7.4]{Kav14} it suffices to consider $B=B(\ell^2)$ and $I=\cK$. We use the following results of Kavruk.

\begin{theorem}[\cite{Kav14}]\label{thm:kavruk}
Let $X$ be a finite-dimensional operator system and let $\cQ=B(\ell^2)/\cK$ be the Calkin algebra.
\begin{enumerate}[label=(K\arabic*)]
\item\label{K:LLP} $X$ has the LP iff $X\omin B(H)=X\omax B(H)$ for every (equivalently one infinite-dimensional separable) Hilbert space $H$ \cite[Thm.~4.3, \S4.2]{Kav14}.
\item\label{K:dual} $X$ has the LP iff $X^d$ is exact \cite[Thm.~6.6]{Kav14}.
\end{enumerate}
\end{theorem}

Every operator subsystem of $M_n$ is exact, since exactness passes
to subsystems \cite{KPTT2,Kav14}. In particular $\cS_G$ is exact
and $\cS_G^d$ has LP by duality.

A unital C$^*$-algebra $A\subseteq\BH$ has the \emph{WEP} if the inclusion $A\to A^{**}$ extends to a ucp map $B(H)\to A^{**}$. Equivalently, the canonical map $D\omax A\to D\omax\BH$ is injective for every C$^*$-algebra $D$; see \cite{Pisier}. These conditions are independent of the faithful representation.

\begin{remark}\label{rem:LPnecessary}
If a finite-dimensional $X$ characterizes the WEP, then $B(H)\in\Cl(X)$ ($B(H)$ is injective), so $X$ has the LP by \ref{K:LLP}, and $X^d$ is exact by \ref{K:dual}.
\end{remark}

For $x,y$ self-adjoint write $x<y$ if $y-x\ge\delta1$ for some $\delta>0$. Following \cite{KavRiesz}, a unital $A\subseteq\BH$ has the \emph{complete $(2,3)$-tight Riesz interpolation property} if, for every $p$, every $x_1,x_2,y_1,y_2,y_3\in M_p(A)_{sa}$ and every $b\in M_p(\BH)_{sa}$ with $x_i<b<y_j$ for all $i,j$, there is $a\in M_p(A)_{sa}$ with $x_i<a<y_j$ for all $i,j$.

\begin{theorem}[Kavruk {\cite[Thm.~0.4]{KavRiesz}}]\label{thm:riesz}
A unital C$^*$-algebra $A$ has the WEP iff it has the complete $(2,3)$-tight Riesz interpolation property in $\BH$. This does not depend on the faithful representation $A\subseteq\BH$.
\end{theorem}

We refer the reader to \cite[Theorem 4.43]{SinclairMT} for an alternate proof of this result.

\subsection{CP-stability}
We recall the concept of CP-stability, as introduced in \cite{GS}. For a finite-dimensional operator system $X$, write $\|\phi\|_k$ for the norm of $\id_{M_k}\otimes\phi$. The system $X$ is \emph{CP-stable} if for every $\varepsilon>0$ there are $k$ and $\delta>0$ such that every unital linear map $\phi:X\to A$ into a unital C$^*$-algebra with $\|\phi\|_k\le1+\delta$ is within $\varepsilon$, in operator norm, of a ucp map $X\to A$. The constants must be independent of $A$.

The equivalence of LP and CP-stability, including ultrapower lifting, is proved in \cite[Prop.~2.5]{SinclairCP}; dual exactness is treated in \cite[Prop.~2.6]{SinclairCP}. We use the formulation below from \cite[Thm.~4.19]{SinclairMT}.

\begin{theorem}\label{thm:cpstable}
For finite-dimensional $X$, LP is equivalent to CP-stability and to
the following ultraproduct lifting property:
for every sequence of unital C$^*$-algebras $A_j$ and every free
ultrafilter $\mathcal U$, each ucp map
$X\to\prod_{\mathcal U}A_j$ lifts to a ucp map $X\to\prod_j A_j$.
It suffices to test sequences of matrix algebras.
\end{theorem}

In the model-theoretic formulation, LP is equivalent to definability
of the ucp-map locus in the language of C$^*$-algebras
\cite[Rem.~4.20]{SinclairMT}.
WEP corresponds instead to positive existential closure: finite systems of strict linear matrix inequalities with parameters in $A$ that are solvable in a containing operatorsystem are solvable in $A$ \cite[Prop.~4.33]{SinclairMT}.

\subsection{Malnormal matrices}

Write $\tau_m=\operatorname{Tr}/m$, and equip $M_m$ with the
unnormalized Hilbert--Schmidt norm
\[
  \|X\|_2=\bigl(\operatorname{Tr}(X^*X)\bigr)^{1/2}.
\]
A matrix $Z\in M_m$ is said to be \emph{$\kappa$-malnormal} if 
\begin{equation}\label{eq:malnormality}
  \|[Z,X]\|_2^2
  \geq \kappa\|X-\tau_m(X)I\|_2^2
  \qquad (X=X^*\in M_m).
\end{equation}
Thus, a self-adjoint matrix which approximately commutes with $Z$
must be close to a scalar. The restriction to self-adjoint matrices
is essential, since $Z$ itself belongs to the kernel of its commutator
map.

We use the following existence theorem of
Mulcahy and the second author.

\begin{theorem}[\cite{MS}]\label{thm:malnormal-matrices}
There are a constant $0<\kappa\leq 1$, integers $m_j\to\infty$,
and contractions $Z_j\in M_{m_j}$ so that each $Z_j$ is $\kappa$-malnormal.
\end{theorem}

\subsection{Fourier analysis on polygonal systems}

\begin{lemma}[Fourier description of polygon cones]
\label{lem:polygon-fourier-cones}
Let $k\ge3$, put $\zeta=e^{2\pi i/k}$, and let
\[
 \cP_k=\operatorname{span}\{1,z,z^*\}
 \subseteq C(\mathbb Z_k)\cong\mathbb C^k,
 \qquad z(j)=\zeta^j,
\]
with its inherited matrix ordering. For $N\ge1$, evaluation identifies
$M_N(\cP_k)^+$ with the cone
\[
 \mathcal K_N^{(k)}
 =
 \left\{(K_j)_{j=0}^{k-1}\in(M_N^+)^k:
   \sum_{j=0}^{k-1}\zeta^{-\ell j}K_j=0
   \quad(2\le\ell\le k-2)
 \right\}.
\]
The list of equations is empty when $k=3$. Since the $K_j$ are
self-adjoint, it is equivalent to impose only the equations
$2\le\ell\le\lfloor k/2\rfloor$.

More explicitly, evaluation sends
\[
 X=A\otimes1+B\otimes z+B^*\otimes z^*,
 \qquad A=A^*,
\]
to the tuple
\[
 K_j=A+\zeta^jB+\zeta^{-j}B^*
 \qquad(0\le j\le k-1).
\]
Its inverse is given by
\[
 A=\frac1k\sum_{j=0}^{k-1}K_j,
 \qquad
 B=\frac1k\sum_{j=0}^{k-1}\zeta^{-j}K_j.
\]
In particular, $S_K:=\sum_jK_j=kA$.
\end{lemma}

\begin{proof}
The inclusion $\cP_k\subseteq\mathbb C^k$ is a complete order
embedding. Thus a self-adjoint $X\in M_N(\cP_k)$ is positive if and
only if each evaluation $K_j=X(j)$ is positive. Since $k\ge3$,
the functions $1,z,z^*$ are linearly independent, so $X$ has a
unique expression of the displayed form. Orthogonality of the
characters of $\mathbb Z_k$ gives all the stated Fourier equations
and the formulas for $A$ and $B$.

Conversely, suppose $(K_j)\in\mathcal K_N^{(k)}$ and define
\[
 \widehat K(\ell)=\frac1k\sum_{j=0}^{k-1}
                    \zeta^{-\ell j}K_j
 \qquad(\ell\in\mathbb Z_k).
\]
Self-adjointness of the $K_j$ gives
$\widehat K(-\ell)=\widehat K(\ell)^*$.
The defining equations therefore say that the only possibly nonzero
Fourier coefficients occur at $0,1,-1$.
Fourier inversion yields
\[
 K_j=\widehat K(0)+\zeta^j\widehat K(1)
                      +\zeta^{-j}\widehat K(1)^*.
\]
Consequently the inverse formula defines an element of
$M_N(\cP_k)$ whose evaluations are precisely the positive matrices
$K_j$, and hence that element is positive. The same adjoint relation
shows that the equations indexed by
$2\le\ell\le\lfloor k/2\rfloor$ imply all the remaining equations.
\end{proof}

Note that for the pentagon, the forbidden Fourier modes form exactly one adjoint
pair, so a single complex matrix equation suffices:
\[
 \mathcal K_N^{(5)}
 =\left\{(K_j)_{j=0}^4\in(M_N^+)^5:
           \sum_{j=0}^4\zeta^{-2j}K_j=0\right\},
 \qquad \zeta=e^{2\pi i/5}.
\]

\subsection{Graphs}
For a graph $G$, the graphs $K_{2,3}$, $K_{2,2,2}$, $2K_1+P_4$, $C_k$ ($k\ge5$), $\overline{C_6}$ and $\overline{P_6}$ are McCullough's forbidden induced subgraphs. $G$ is \emph{$2$-chordal} iff it contains none of them as an induced subgraph \cite{McC}; see also \cite{Laurent} and \cite[Thm.~2.1]{DR}. For $m\ge1$, $G^{(m)}$ denotes the $m$-clique blow-up of $G$. An \emph{induced minor} of $G$ is a graph obtained by vertex deletions and edge contractions. Every graph on at most four vertices is $2$-chordal.

\section{Uniform separation and nonlifting for the pentagon}\label{sec:uniformgap}

We prove Theorem~\ref{thm:thmB} directly from the pentagon Fourier
constraint and Theorem \ref{thm:malnormal-matrices}. The proof constructs a positive functional $F$ that vanishes on a nonzero positive element but is uniformly positive on positive elements with small matrix support. Subtracting a small multiple of the trace functional therefore preserves positivity on small-support tests while
destroying positivity on the chosen witness. By the small-support characterization of $r$-positivity, the shifted functional corresponds to an $r$-positive map that is not completely positive. Quantitative control of the witness and the unital normalization then gives a uniform distance from the ucp maps.

The main work is to establish the lower bound on small supports.
The frame and Fourier constraint turn a positive element with small
matrix support and small value under $F$ into a low-rank positive
matrix $D$ of controlled mass, with small commutators in trace norm.
A commutator estimate derived from Powers--St{\o}rmer then transfers
this control to $\sqrt D$, where malnormality applies.
The identity $\|\sqrt D\|_2^2=\Tr D$ makes the resulting obstruction
independent of the dimension.

Let $\cP_5=\operatorname{span}\{1,z,z^*\}\subset\mathbb C^5$,
where $z(j)=e^{2\pi ij/5}$ for $j=0,\ldots,4$.
All Schatten norms use the ordinary, unnormalized trace.

\begin{theorem}\label{thm:uniformgap}
Suppose $Z\in M_m$ is a contraction satisfying \eqref{eq:malnormality}. For every integer
$r\ge1$ with $m\ge10r$, there is a unital $r$-positive map
$\phi:\cP_5\to M_{5m}$ such that
\begin{equation*}
 \inf_{\psi\in\UCP(\cP_5,M_{5m})}
       \|\phi(z)-\psi(z)\|\ge\frac{\kappa^2}{2^{51}}.
\end{equation*}
The map is specified below by support projections and unital normalization.
\end{theorem}

Taking $r=2k$ and malnormal dimensions $m\ge 20k$ will give Theorem~\ref{thm:thmB}.
We keep track of constants to show explicitly that the separation is
independent of both $r$ and the target dimension. No optimization of
the constants is intended.

\subsection{The frame and Fourier constraint}
Put
\[
A=2I+\operatorname{Re}Z,\qquad B=2I+\operatorname{Im}Z.
\]
Then $I\le A,B\le3I$. For self-adjoint $X$,
\begin{equation}
\|[A,X]\|_2^2+\|[B,X]\|_2^2
=\|[Z,X]\|_2^2
\ge\kappa\|X-\tau_m(X)I\|_2^2.
\label{eq:ug-3}
\end{equation}
The equality follows because the Hilbert--Schmidt inner product of the
two skew-adjoint commutators is real.

Let $N=5m$, $\zeta=e^{2\pi i/5}$, and define
\begin{equation*}
V=\begin{pmatrix}
I&0&0\\ I&B&-BA^{-1}\\0&I&0\\0&I&A\\A^{-1}B&0&I
\end{pmatrix},\qquad
Q=VV^*,\qquad R=\diag(I,\zeta I,\zeta^2I,\zeta^3I,\zeta^4I).
\end{equation*}
The block indices are $0,1,2,3,4$. The matrix $V$ has full column rank: its rows $0,2,3$ suffice to recover its argument, since $A$ is invertible.
Let $P$ be the orthogonal projection onto its range and $E=I-P$.
Set
\begin{equation}
H_j=R^jQR^{-j},\qquad E_j=R^jER^{-j}.
\label{eq:ug-5}
\end{equation}
Direct multiplication gives $Q_{ab}=0$ when $a-b\equiv\pm2\pmod5$.
Thus $H_j\ge0$ and $\sum_j\zeta^{-2j}H_j=0$.
Also $\Tr E=2m$.

\begin{remark}
    The motivation for the construction is as follows. A positive matrix $C$ supported on the range of $V$ and satisfying the pentagon zero pattern forces the decomposition $C = V(I_3\otimes D)V^*$, with $D$ commuting with both $A$ and $B$. Malnormality then forces $D$ to be scalar. A low rank requirement imposed below excludes a nonzero scalar. The goal of the estimates that follow is to make this incompatibility quantitative.
\end{remark}

For later use,
\begin{equation*}
\|V\|^2\le41,\qquad \Tr Q\ge5m.
\end{equation*}
For the first bound dominate the block norms of $V$ by the scalar matrix
with rows
\[
(1,0,0),\ (1,3,3),\ (0,1,0),\ (0,1,3),\ (3,0,1),
\]
whose Frobenius norm squared is $41$.
For the second, each diagonal block of $Q$ is at least $I$.

By Lemma \ref{lem:polygon-fourier-cones}, we identify $M_N(\cP_5)^+$ with
\[
\mathcal K_N := \mathcal K_N^{(5)} =\{K=(K_j)_{j=0}^4:K_j\ge0,\quad
                         \sum_j\zeta^{-2j}K_j=0\}.
\]
Put 
\[
S_K :=\sum_jK_j\quad \textup{and}\quad F(K) :=\sum_j\Tr(E_jK_j).
\]
Write $H=(H_j)_{j=0}^4\in\mathcal K_N$. 
Since $E_jH_j=R^jEQ R^{-j}=0$ for every $j$, we have $F(H)=0$.

\begin{lemma}\label{lem:pentagontwirl}
If $K\in\mathcal K_N$, $\Tr S_K=1$, and $\rank S_K\le r$, then
\begin{equation}
C=\sum_{j=0}^4R^{-j}K_jR^j
\label{eq:ug-7}
\end{equation}
satisfies $C\ge0$, $\Tr C=1$, $\rank C\le5r$, and
$C_{ab}=0$ for $a-b\equiv\pm2\pmod5$. Moreover $\Tr(EC)=F(K)$.
\end{lemma}
\begin{proof}
Each $K_j$ has range in $\ran S_K$, so its rank is at most $r$.
Ranks are subadditive and conjugation preserves rank. The $(a,b)$ block
of \eqref{eq:ug-7} is $\sum_j\zeta^{-j(a-b)}(K_j)_{ab}$, which vanishes on the stated
non-edges. The trace identity follows by cyclicity.
\end{proof}

\begin{remark}
The functional
\[
F(K)=\sum_j\Tr(E_jK_j)
\]
is nonnegative on the entire positive cone and satisfies $F(H)=0$
for the positive witness $H$ constructed above. Thus $F$ itself
corresponds to a completely positive map.

The remaining task is to prove that, for a constant $\delta_*>0$,
\[
F(K)\ge \delta_*\Tr\Bigl(\sum_jK_j\Bigr)
\qquad
\text{whenever}\qquad
\rank\Bigl(\sum_jK_j\Bigr)\le r.
\]
Once this is established, subtracting
$\varepsilon\Tr(\sum_jK_j)$, with $0<\varepsilon<\delta_*$,
produces a functional that is nonnegative on all such small-support
tests but strictly negative at $H$. This is the separation from
which the desired maps will be obtained.
\end{remark}

\subsection{Trace-norm stability}
\begin{lemma}[Block stability]\label{lem:block-stability}
Let $C$ be as in Lemma~\ref{lem:pentagontwirl}, and put
$t=\Tr(EC)$ and $\delta=\|C-PCP\|_1$. There are positive matrices
$X\in M_3(M_m)$ and $D\in M_m$ such that $PCP=VXV^*$,
$\rank D\le5r$, $\delta\le2\sqrt t$, and
\[
\begin{aligned}
\|X-I_3\otimes D\|_1&\le C_1\delta,\\
\|[A,D]\|_1+\|[B,D]\|_1&\le C_2\delta,\\
3\Tr D&\ge(1-t)/41-C_1\delta.
\end{aligned}
\]
One may take $C_1=1862$ and $C_2=1386$.
\end{lemma}
\begin{proof}
Let $C$ be as in Lemma~\ref{lem:pentagontwirl}, and set
\begin{equation*}
t=\Tr(EC),\qquad Y=PCP=VXV^*,\qquad
X=(V^*V)^{-1}V^*CV(V^*V)^{-1}\ge0.
\end{equation*}
We have $\rank X\le5r$ and $\Tr Y=1-t$.
Write $\delta=\|C-Y\|_1$. Schatten H\"older gives
\begin{equation}
\delta\le\|EC\|_1+\|PCE\|_1\le2\sqrt t.
\label{eq:ug-9}
\end{equation}
For example $EC=(EC^{1/2})C^{1/2}$ and
$\|EC^{1/2}\|_2^2=t$; the other term is treated similarly.
Every non-edge block of $Y$ has trace norm at most $\delta$.

Write the $3$ by $3$ block matrix $X$ as
\begin{equation*}
X=\begin{pmatrix}D_0&U&W\\U^*&D&T\\W^*&T^*&D_2\end{pmatrix}.
\end{equation*}
The diagonal blocks are positive and $\rank D\le5r$.
The $(0,2),(0,3),(2,4)$ blocks of $Y$ are respectively
\[
U,\qquad U+WA,\qquad U^*BA^{-1}+T.
\]
Since $\|A^{-1}\|,\|B^{-1}\|\le1$ and $\|A\|,\|B\|\le3$,
\begin{equation}
\|U\|_1\le\delta,\qquad \|W\|_1\le2\delta,
\qquad \|T\|_1\le4\delta.
\label{eq:ug-11}
\end{equation}

The $(1,3)$ block is
\[
Y_{13}=U+WA+BD+BTA-BA^{-1}T^*-BA^{-1}D_2A.
\]
The four off-diagonal terms have total trace norm at most
$(1+6+36+12)\delta=55\delta$. Hence
\begin{equation}
\|D-A^{-1}D_2A\|_1\le56\delta.
\label{eq:ug-12}
\end{equation}
Taking adjoints gives the analogous estimate with $AD_2A^{-1}$.
Multiplying \eqref{eq:ug-12} on the left by $A$, and its adjoint on the right by $A$,
gives
\[
\|AD-D_2A\|_1,\ \|DA-AD_2\|_1\le168\delta.
\]
Since $[A^2,D]=A(AD-D_2A)-(DA-AD_2)A$, it follows that $\|[A^2,D]\|_1\le 1008\delta$.


For any matrix $L$, writing $A=2I+J$ with $\|J\|\le1$ gives
\[
    4\|L\|_1 \le \|AL+LA\|_1+\|JL+LJ\|_1
    \le \|AL+LA\|_1+2\|L\|_1.
\]
Consequently,
\[
    2\|L\|_1\le\|AL+LA\|_1.
\]
Applying this with $L=[A,D]$ and using $A[A,D]+[A,D]A=[A^2,D]$, we obtain $\|[A,D]\|_1\le504\delta$.
Moreover,
\[
(D_2-D)A=[A,D]-(AD-D_2A).
\]
Since $\|A^{-1}\|\le1$, it follows that
\begin{equation}
\|[A,D]\|_1\le504\delta,\qquad
\|D_2-D\|_1\le(504+168)\delta=672\delta.
\label{eq:ug-13}
\end{equation}

Likewise,
\[
    Y_{14}=D_0BA^{-1}+W+BU^*BA^{-1}+BT-BA^{-1}W^*BA^{-1}-BA^{-1}D_2.
\]
The four off-diagonal terms cost at most $(2+9+12+18)\delta=41\delta$. 
Thus the two main terms have difference of trace norm at most $42\delta$. Multiply on the right by $A$ and use
\eqref{eq:ug-12} to get
\[
\|D_0B-BD\|_1\le(126+168)\delta=294\delta.
\]
Set $G=BD-D_0B$, so that $\|G\|_1\le294\delta$.
Since $B,D,D_0$ are self-adjoint,
\[
[B^2,D]=BG-G^*B,
\qquad
\|[B^2,D]\|_1\le2\|B\|\|G\|_1\le1764\delta.
\]

The preceding elementary bound also applies to $B$, since
$\|B-2I\|\le1$, and therefore $\|[B,D]\|_1\le882\delta$.
Finally, $(D_0-D)B=[B,D]-G$ and $\|B^{-1}\|\le1$ give
\begin{equation}
\|[B,D]\|_1\le882\delta,\qquad
\|D_0-D\|_1\le(882+294)\delta=1176\delta.
\label{eq:ug-14}
\end{equation}
Combining \eqref{eq:ug-11}, \eqref{eq:ug-13}, \eqref{eq:ug-14},
\begin{equation}
\|X-I_3\otimes D\|_1\le1862\delta,
\qquad
\|[A,D]\|_1+\|[B,D]\|_1\le1386\delta.
\label{eq:ug-15}
\end{equation}
As $\Tr Y\le41\Tr X$, these inequalities also give
\begin{equation*}
3\Tr D\ge\frac{1-t}{41}-1862\delta.
\end{equation*}
In particular, if
\begin{equation}
\sqrt t\le\frac1{610736}=\frac1{8\cdot41\cdot1862},
\quad\text{then}\quad \Tr D\ge\frac1{492}.
\label{eq:ug-17}
\end{equation}
Indeed, $t<1/2$, and $1862\delta\le1/164$ by \eqref{eq:ug-9}. \qedhere
\end{proof}

\subsection{Square roots and the uniform gap}
We recall the classical Powers--St\o rmer inequality \cite[Lemma~4.1]{PS}: for positive matrices $S,T$, $\|S-T\|_2^2\le\|S^2-T^2\|_1$. Indeed, set $L=S-T$ and $J=\operatorname{sign}(L)$. Trace-norm duality gives
\[
\|S^2-T^2\|_1\ge\Tr J(SL+LT)=\Tr|L|(S+T)\ge\Tr L^2.
\]
The last inequality follows as the difference is
$2\Tr(L_+T)+2\Tr(L_-S)\ge0$.

We will need the following variation.

\begin{lemma}\label{lem:pentagon-ps}
If $I\le A\le3I$ and $D\ge0$, then
\begin{equation}
\|[A,\sqrt D]\|_2^2\le4\|[A,D]\|_1.
\label{eq:ug-18}
\end{equation}
\end{lemma}

\begin{proof}
For \eqref{eq:ug-18}, diagonalize $A$. Its eigenvalue differences belong to $[-2,2]$,
and $|a-b|\le2|e^{ia}-e^{ib}|$ on this interval. Consequently
\[
\begin{split}
\|[A,\sqrt D]\|_2^2
&\le4\|[e^{iA},\sqrt D]\|_2^2\\
&\le4\|e^{iA}De^{-iA}-D\|_1
\le4\|[A,D]\|_1.
\end{split}
\]
The middle step is the Powers--St\o rmer inequality; the last follows by integrating the derivative of $s\mapsto e^{isA}De^{-isA}$ for $0\le s\le1$.
\end{proof}

Apply \eqref{eq:ug-3} to $\sqrt D$ and use \eqref{eq:ug-15}, \eqref{eq:ug-18}, \eqref{eq:ug-9}:
\begin{equation}
\kappa\left(\Tr D-\frac{(\Tr\sqrt D)^2}{m}\right)
\le5544\delta\le11088\sqrt t.
\label{eq:ug-19}
\end{equation}
The rank estimate is now dimension-free in the useful direction:
\begin{equation}
(\Tr\sqrt D)^2\le\rank(D)\Tr D\le5r\Tr D.
\label{eq:ug-20}
\end{equation}
If $m\ge10r$, the parentheses in \eqref{eq:ug-19} are at least $\Tr D/2$.

\begin{proposition}\label{prop:pentagon-leakage}
Under \eqref{eq:malnormality}, for every $K\in\mathcal K_{5m}$ with $\Tr S_K=1$ and
$\rank S_K\le r\le m/10$,
\begin{equation*}
F(K)\ge\delta_*:=\frac{\kappa^2}{2^{48}}.
\end{equation*}
\end{proposition}
\begin{proof}
Suppose $t=F(K)<\kappa^2/2^{48}$. Since $\kappa\le1$,
$\sqrt t<\kappa/2^{24}\le1/2^{24}<1/610736$, so \eqref{eq:ug-17} applies.
Equations \eqref{eq:ug-19}--\eqref{eq:ug-20} give
\[
\frac\kappa{984}\le11088\sqrt t
<\frac{11088\kappa}{2^{24}},
\]
which is impossible since $984\cdot11088=10910592<2^{24}$.
\end{proof}

The use of $\sqrt D$ in \eqref{eq:ug-19}--\eqref{eq:ug-20}, rather than $D$, is essential: its
Hilbert--Schmidt norm squared is the mass $\Tr D$, which is bounded below.

We have now established the two properties of $F$ described above.
Before constructing the separating maps, we isolate the
small-support characterization of positivity and the quantitative
normalization argument for a general finite-dimensional operator
system.

\subsection{Small matrix supports and quantitative separation}
\label{subsec:small-supports}

The rank restriction in Proposition~\ref{prop:pentagon-leakage} comes from
the level at which positivity is tested. We isolate this mechanism for
finite-dimensional operator systems, together with the quantitative
normalization and separation argument needed below.

Let $S$ be a finite-dimensional operator system and let $\omega$ be a
faithful state on $S$. For $X\in M_N(S)$, write
\[
\rho_\omega(X)=(\operatorname{id}_{M_N}\otimes\omega)(X),
\qquad \tau_\omega(X)=\Tr\rho_\omega(X).
\]
For a linear map $\Phi:S\to M_N$, put
\[
f_\Phi(X)=\langle\Omega_N,
 (\operatorname{id}_{M_N}\otimes\Phi)(X)\Omega_N\rangle,
\qquad \Omega_N=\sum_{a=1}^N e_a\otimes e_a.
\]
The correspondence $\Phi\mapsto f_\Phi$ is a linear bijection from
$\mathcal L(S,M_N)$ onto $M_N(S)^*$: explicitly,
$\Phi(s)_{ab}=f_\Phi(E_{ab}\otimes s)$.

\begin{lemma}[Matrix support and positivity]\label{lem:matrix-support}
Fix $1\le r\le N$. A linear map $\Phi:S\to M_N$ is $r$-positive if and
only if $f_\Phi(X)\ge0$ for every $X\in M_N(S)^+$ with
$\rank\rho_\omega(X)\le r$.
For positive $X$, this rank is independent of the faithful state:
it is the least rank of a projection $p\in M_N$ satisfying
$X=(p\otimes1)X(p\otimes1)$.
\end{lemma}
\begin{proof}
If $v\in\ker\rho_\omega(X)$, then $v^*Xv\in S^+$ and
$\omega(v^*Xv)=0$, so faithfulness gives $v^*Xv=0$.
In a concrete representation of $S$, positivity of $X$ implies that
$X$ annihilates $v\otimes\mathcal H$.
Thus the support projection of $\rho_\omega(X)$ supports $X$;
conversely, any scalar projection supporting $X$ also supports
$\rho_\omega(X)$. This proves the assertion about rank.

It follows that the positive $X$ with $\rank\rho_\omega(X)\le r$
are exactly those of the form $X=L^*YL$, where
$Y\in M_r(S)^+$ and $L:\mathbb C^N\to\mathbb C^r$.
For these matrices,
\[
f_\Phi(L^*YL)=
\langle (L\otimes I_N)\Omega_N,
 (\operatorname{id}_{M_r}\otimes\Phi)(Y)(L\otimes I_N)\Omega_N\rangle.
\]
Every vector in $\mathbb C^r\otimes\mathbb C^N$ has the displayed form,
so nonnegativity of these expressions is precisely $r$-positivity.
\end{proof}

Here rank measures support in the scalar matrix factor. In particular,
if $S\subseteq\mathbb C^d$ and $\omega(f)=d^{-1}\sum_jf(j)$, a positive
matrix is a tuple $K=(K_j)$ and
\[
\rho_\omega(K)=\frac1d\sum_jK_j,
\qquad
\rank\rho_\omega(K)=\rank\Bigl(\sum_jK_j\Bigr).
\]
The lemma is an elementary form of the duality underlying the super
$r$-maximal operator-system construction; see \cite{Xhabli}.
For matrix algebras, the cone generated by these small-support positive
elements is the cone of positive operators of Schmidt number at most $r$;
see \cite{JKPP}.

\begin{proposition}[Quantitative separation from a support gap]
\label{prop:support-gap}
Fix $1\le r\le N$. Let $F\in M_N(S)^*$ be Hermitian, and suppose that,
for some $\delta>0$,
\begin{equation}
F(X)\ge\delta\tau_\omega(X)
\quad\text{whenever }X\in M_N(S)^+,
\quad\rank\rho_\omega(X)\le r.
\label{eq:support-gap}
\end{equation}
Suppose $0\ne H\in M_N(S)^+$ satisfies $F(H)=0$ and has a decomposition
\begin{equation}
H=A_0\otimes1+
 \sum_{a=1}^q(A_a\otimes s_a+A_a^*\otimes s_a^*),
\qquad A_0=A_0^*,\quad \|s_a\|\le1.
\label{eq:support-witness}
\end{equation}
Set $b_H=2\sum_a\|A_a\|>0$ and $\beta=F(I_N\otimes1)$.
For $0<\theta<\delta$, define $\Psi:S\to M_N$ by
$f_\Psi=F-\theta\tau_\omega$, and put
\[
D_*=\Psi(1),\qquad
\phi=D_*^{-1/2}\Psi(\,\cdot\,)D_*^{-1/2}.
\]
Then $D_*\ge(\delta-\theta)I_N$, $\Tr D_*=\beta-\theta N$, and
$\phi$ is unital and $r$-positive. Every ucp map $\psi:S\to M_N$ satisfies
\begin{equation}
\max_a\|\phi(s_a)-\psi(s_a)\|
\ge\frac{\theta\tau_\omega(H)}{b_H(\beta-\theta N)}
\ge\frac{\theta\tau_\omega(H)}{b_H\beta}.
\label{eq:support-separation}
\end{equation}
In particular, the same lower bound holds for $\|\phi-\psi\|$.
\end{proposition}
\begin{proof}
Lemma~\ref{lem:matrix-support} and \eqref{eq:support-gap} show that
$\Psi$ is $r$-positive. Applying the same lemma to
$\Psi-(\delta-\theta)\omega(\,\cdot\,)I_N$ shows that this map is also
$r$-positive, since its associated functional is $F-\delta\tau_\omega$.
Evaluation at $1$ gives $D_*\ge(\delta-\theta)I_N>0$.
Also $\Tr D_*=f_\Psi(I_N\otimes1)=\beta-\theta N$.
Congruence by $D_*^{-1/2}$ therefore makes $\Psi$ unital while preserving
$r$-positivity.

For $y=(I_N\otimes D_*^{1/2})\Omega_N$, normalization cancels exactly:
\begin{equation}
\langle y,(\operatorname{id}\otimes\phi)(H)y\rangle
=f_\Psi(H)=-\theta\tau_\omega(H),
\qquad \|y\|^2=\Tr D_*.
\label{eq:support-pairing}
\end{equation}
Fix a ucp map $\psi$ and write
$d=\max_a\|\phi(s_a)-\psi(s_a)\|$.
Both maps preserve adjoints, and unitality cancels the constant term
in \eqref{eq:support-witness}. Hence
\[
\|(\operatorname{id}\otimes(\phi-\psi))(H)\|\le b_Hd.
\]
Since $(\operatorname{id}\otimes\psi)(H)\ge0$, equation
\eqref{eq:support-pairing} gives
\[
\theta\tau_\omega(H)
\le-\langle y,(\operatorname{id}\otimes(\phi-\psi))(H)y\rangle
\le b_Hd\Tr D_*.
\]
This proves \eqref{eq:support-separation}; the numerator is positive
because $\omega$ is faithful and $H\ne0$.
\end{proof}

Taking $\theta=\delta/2$, the lower bound is at least
$\delta\tau_\omega(H)/(2b_H\beta)$.
Thus a lower bound for $\delta$ and an upper bound for
$b_H\beta/\tau_\omega(H)$, both independent of $r$ and $N$, give uniform
separation from ucp maps. If such data exist for arbitrarily large $r$
for a fixed $S$, then $S$ fails CP-stability: take $r\ge2k$ and use that
unital $2k$-positive maps are $k$-contractive.
The next application supplies precisely these two bounds.

\subsection{Application to the pentagonal system}
\label{subsec:pentagon-support-application}
Return to $S=\cP_5$ and $N=5m$. Choose the faithful state
$\omega(f)=\frac15\sum_{j=0}^4f(j)$. For a positive tuple $K$,
\[
\rho_\omega(K)=\frac15 S_K,\qquad
\tau_\omega(K)=\frac15\Tr S_K.
\]
By homogeneity, Proposition~\ref{prop:pentagon-leakage} says that
\[
F(K)=\sum_j\Tr(E_jK_j)\ge\delta_*\Tr S_K
=5\delta_*\tau_\omega(K)
\quad\text{if }\rank S_K\le r.
\]
For zero trace the tuple is zero, so this includes all positive tuples
with the required support bound. Thus \eqref{eq:support-gap} holds with
$\delta=5\delta_*$. This explains the role of the low-rank hypothesis:
it is exactly the restriction arising from an $r$-level positivity test.
The twirl turns it into $\rank C\le5r$, and the pullback and principal
compression give $\rank D\le5r$. With $m\ge10r$, the variance estimate
\eqref{eq:ug-20} keeps $\sqrt D$ away from scalars by a fixed proportion
of its mass; malnormality then gives the support gap.

Put $\varepsilon=\delta_*/2=\kappa^2/2^{49}$ and take
$\theta=5\varepsilon=\delta/2$ in Proposition~\ref{prop:support-gap}.
The corresponding map is
\begin{equation*}
\Psi(f)=\sum_{j=0}^4 f(j)E_j^{\mathsf T}
 -\varepsilon\Bigl(\sum_{j=0}^4f(j)\Bigr)I_N,
\qquad f\in\cP_5,
\end{equation*}
because
\begin{equation*}
f_\Psi(K)=F(K)-\varepsilon\Tr S_K
=F(K)-5\varepsilon\tau_\omega(K).
\end{equation*}
In particular,
\[
D_*=\Psi(1)=\sum_jE_j^{\mathsf T}-5\varepsilon I_N
\ge5\varepsilon I_N,
\]
and
\begin{equation*}
\phi(f)=D_*^{-1/2}\Psi(f)D_*^{-1/2}
\end{equation*}
is unital and $r$-positive. Since $\Tr E_j=2m$,
$\beta=F(I_N\otimes1)=10m$, and
\begin{equation*}
\Tr D_*=10m-25m\varepsilon\le10m.
\end{equation*}

The witness is the positive tuple $H$ of \eqref{eq:ug-5}.
Since $E_jH_j=R^jEQ R^{-j}=0$, it satisfies $F(H)=0$, while
$\tau_\omega(H)=\Tr Q\ge5m$.
Let $Q_{\mathrm{diag}}$ denote the block diagonal part of $Q$ and set
\[
L=\begin{pmatrix}
0&0&0&0&BA^{-1}\\
I&0&0&0&0\\
0&B&0&0&0\\
0&0&I&0&0\\
0&0&0&A&0
\end{pmatrix}.
\]
The zero pattern of $Q$ gives
\[
H=Q_{\mathrm{diag}}\otimes1+L\otimes z+L^*\otimes z^*.
\]
The matrix $L$ is a block diagonal matrix with blocks
$BA^{-1},I,B,I,A$ times a unitary cyclic permutation matrix, so
$\|L\|\le3$. Thus \eqref{eq:support-witness} holds with the single
contraction $s_1=z$ and $b_H=2\|L\|\le6$.
For $y=(I_N\otimes D_*^{1/2})\Omega_N$, the general witness identity becomes
\begin{equation*}
\langle y,(\operatorname{id}\otimes\phi)(H)y\rangle
=-5\varepsilon\Tr Q,
\qquad \|y\|^2=\Tr D_*.
\end{equation*}
Consequently, \eqref{eq:support-separation} gives, for every ucp $\psi$,
\[
\|\phi(z)-\psi(z)\|
\ge\frac{5\varepsilon\Tr Q}{6\Tr D_*}
\ge\frac{5\varepsilon}{12}
\ge\frac\varepsilon4=\frac{\kappa^2}{2^{51}}.
\]
This proves Theorem~\ref{thm:uniformgap}.

\begin{corollary}[Matrix-target instability]\label{cor:pentagon-sequence}
There is a sequence of unital $2k$-positive maps
$\phi_k:\cP_5\to M_{n_k}$ with $n_k\to\infty$ such that
\[
\|\phi_k\|_k=1,\qquad
\inf_{\psi\in\UCP(\cP_5,M_{n_k})}
\|\phi_k(z)-\psi(z)\|\ge c_0:=\frac{\kappa^2}{2^{51}}.
\]
In particular $\cP_5$ fails CP-stability and $\cP_5^d$ is not exact.
\end{corollary}

\begin{proof}
Choose malnormal dimensions $m_k\to\infty$ with $m_k\ge20k$ and
apply Theorem~\ref{thm:uniformgap} with $r=2k$, initially taking
$n_k=5m_k$. A unital $2k$-positive map is $k$-contractive: apply its
$2k$-th amplification to the positive block matrix
$\left(\begin{smallmatrix}I&x\\x^*&I\end{smallmatrix}\right)$
for $x\in M_k(\cP_5)$ of norm at most one. Unitality gives equality
of the amplification norm with one. Since $\|z\|=1$, separation on
$z$ also bounds the ordinary map-norm distance from below. This
contradicts CP-stability, and Theorem~\ref{thm:cpstable} gives the
remaining qualitative assertions. \qedhere
\end{proof}

The sequence also gives a direct lifting obstruction, without using
the equivalence with CP-stability.

\begin{corollary}[Nonliftable quotient maps]\label{cor:pentagon-nonlifting}
Let $\phi_k$ be the maps above. The map
\[
\Phi:\cP_5\longrightarrow
\frac{\prod_kM_{n_k}}{\bigoplus_kM_{n_k}},\qquad
\Phi(f)=[(\phi_k(f))_k],
\]
is ucp and has no ucp lift to $\prod_kM_{n_k}$.
\end{corollary}

\begin{proof}
The maps $\phi_k$ are contractive. For every fixed matrix level $s$,
their $s$-th amplifications are positive for all sufficiently large
$k$. Consequently $\Phi$ is well-defined and completely positive;
it is unital. A ucp lift would have ucp coordinates $\psi_k$ with
$\|\phi_k(z)-\psi_k(z)\|\to0$, contrary to the uniform separation.
\end{proof}


\section{Relative completion and the graph dichotomy}
\label{sec:dictionary}\label{sec:dichotomy}

We determine the tensor-equality classes of graph operator systems
and their duals. The positive case is the C$^*$-nuclearity theorem
of Dor-On and Russell. For the converse, we extract a fixed-algebra
consequence of their obstruction constructions: for every
non-$2$-chordal graph, relative positive completion at all matrix
levels characterizes WEP. Commutant transference then gives
nuclearity detection by the original graph system.

\subsection{Approximation, ultrapowers, and the bidual}

Fix a graph $G$ on $[n]$ and a unital C$^*$-algebra $A$. A \emph{$G$-partial matrix over $A$} is a family $a=(a_{ij})_{(i,j)\in E}$ in $A$ with $a_{ji}=a_{ij}^*$. A \emph{completion} of $a$ is a matrix $X\in M_n(A)$ with $X_{ij}=a_{ij}$ for $(i,j)\in E$. Fix a faithful representation $A\subseteq B(K)$. We say $a$ is \emph{$B(K)$-completable} if it has a positive completion in $M_n(B(K))$. For $\varepsilon\ge0$, $a+\varepsilon I$ is the partial matrix with diagonal entries $a_{ii}+\varepsilon1$.

\begin{definition}
$\RC(G,A)$ is the statement: for every $B(K)$-completable $G$-partial matrix $a$ over $A$ and every $\varepsilon>0$, $a+\varepsilon I$ has a positive completion in $M_n(A)$.
\end{definition}

By Lemma~\ref{lem:dict}(i) below, $B(K)$-completability does not depend on the faithful representation, so neither does $\RC(G,A)$. This is the approximate relative completion problem of \cite[Problem~2.6]{DR}.

\begin{lemma}[Exact realizations of approximate completion]\label{lem:compactcompletion}
Let $a$ be a self-adjoint $G$-partial matrix over $A$, and let
$\mathcal U$ be a free ultrafilter on $\mathbb N$. The following are equivalent:
\begin{enumerate}[label=(\roman*)]
\item $a+\varepsilon I$ has a positive completion over $A$ for every $\varepsilon>0$;
\item $a$ has a positive completion over the norm ultrapower
$A^{\mathcal U}=\ell^\infty(A)/\{(x_k):\lim_{\mathcal U}\|x_k\|=0\}$;
\item $a$ has a positive completion over $A^{**}$.
\end{enumerate}
The coefficients of $a$ are embedded diagonally in (ii) and canonically in (iii).
\end{lemma}
\begin{proof}
Choose positive completions $X_k$ of $a+k^{-1}I$. For a positive matrix
$X$, $\|X\|\le\sum_i\|X_{ii}\|$, so the $X_k$ are uniformly bounded.
Their ultrapower class gives (ii), and a weak* cluster point in
$M_n(A^{**})$ gives (iii).

Conversely, a positive matrix over $A^{\mathcal U}$ has bounded positive
representatives $X_k\in M_n(A)$. Its specified entries converge in norm
along $\mathcal U$ to those of $a$. Replacing those entries by $a_{ij}$
changes $X_k$ by a self-adjoint matrix of norm tending to zero.
Adding $\varepsilon I$ absorbs the correction, proving (i).

For (iii), Kaplansky density supplies a bounded net of positive matrices over $A$ converging weak* to the given completion in $M_n(A^{**})$.
Their specified entries converge weakly, in the finite product of copies of $A$, to $a$. The image of the positive cone under restriction to the pattern is convex, so its weak and norm closures agree by Hahn--Banach.
Thus the specified entries can be approximated in norm. Correcting them and adding $\varepsilon I$ proves (i) as before.
\end{proof}

We will also use the elementary fact that finitely many strict linear
matrix inequalities over $A$ which have a solution in $A^{\mathcal U}$
have a solution in $A$: choose bounded representatives for the unknowns
and retain a coordinate where all inequalities hold with a smaller
positive margin. Constants from $A$ are represented by constant sequences.

\begin{proposition}[WEP and relative completion]\label{prop:WEPcompletion}
If $A$ has the WEP, then $\RC(G,M_p(A))$ holds for every finite graph
$G$ and every $p\ge1$.
\end{proposition}
\begin{proof}
Represent $A\subseteq B(H)$ faithfully, and let
$\Theta:B(H)\to A^{**}$ be a weak expectation. Apply
$\id_{M_{np}}\otimes\Theta$ to a positive ambient completion.
The specified entries are fixed, so this gives an exact completion over
$M_p(A^{**})=M_p(A)^{**}$. Apply Lemma~\ref{lem:compactcompletion}.
\end{proof}

\subsection{The tensor dictionary}

Let $\{\delta_{ij}\}_{(i,j)\in E}\subseteq\SGd$ be the dual basis to $\{E_{ij}\}$, and set $t_a:=\sum_{(i,j)\in E}\delta_{ij}\otimes a_{ij}\in\SGd\otimes A$. For the quotient identification we take $\Tr|_{\SG}$ as the order unit of $\SGd$, and $\Tr$ as the order unit of $M_n^d$. These are faithful positive functionals; their normalization does not affect the tensor cones (Remark~\ref{rem:unit}). We reserve $\omega=\frac1n\Tr|_{\SG}$ for the normalized trace state.

\begin{lemma}[Dictionary]\label{lem:dict}
\leavevmode
\begin{enumerate}[label=(\roman*)]
\item $t_a\in(\SGd\omin A)^+$ iff the map $\Phi_a:\SG\to A$, $E_{ij}\mapsto a_{ij}$, is completely positive, iff $a$ is $B(K)$-completable.
\item $t_a\in(\SGd\omax A)^+$ iff for every $\varepsilon>0$, $a+\varepsilon I$ has a positive completion in $M_n(A)$.
\item The same holds at matrix level $p$ with $A$ replaced by $M_p(A)$. Consequently
\[
A\in\Cl(\SGd)\iff \RC(G,M_p(A))\ \text{holds for every }p\ge1 .
\]
\end{enumerate}
\end{lemma}

We write $\cA_G:=\Cl(\SGd)$.

\begin{proof}
(i) For finite-dimensional $\cS$ and any $\cT$, the positive cone of $\cS^d\omin\cT$ consists of the tensors $t$ for which $\Phi_t:\cS\to\cT$ is completely positive (see \cite{KPTT1,FP}). Now $\Phi_a$ is cp into $A$ iff it is cp into $B(K)$. By Arveson's extension theorem this happens iff $\Phi_a$ extends to a cp map $\Psi:M_n\to B(K)$, iff (Choi) there is a positive matrix $[\Psi(E_{ij})]\in M_n(B(K))$, which is precisely a positive completion of $a$.

(ii) Identify $M_n^d$ with $M_n$ via $f\mapsto[f(E_{ij})]_{i,j}$. By Choi's theorem this is a complete order isomorphism carrying $\Tr$ to $I_n$. The restriction map $r:M_n^d\to\SGd$ is the dual of the complete order embedding $\SG\subseteq M_n$, hence a complete quotient map, with kernel corresponding to $J_G=\Span\{E_{ij}:(i,j)\notin E\}\subseteq M_n$ under this identification \cite{FP}. Under the identification, $M_n^d\omax A=M_n(A)$, and $r\otimes\id$ forgets the entries off the pattern of $G$. By Han's theorem \cite{Han}, $r\otimes\id:M_n(A)\to\SGd\omax A$ is a complete quotient map. By definition of the quotient cone, $t_a\ge0$ iff for every $\varepsilon>0$, $t_a+\varepsilon\,(r(\Tr)\otimes1)$ has a positive preimage. Since $r(\Tr)\otimes1$ corresponds to the identity on the diagonal, this preimage is a positive completion of $a+\varepsilon I$.

(iii) By \ref{P:assoc}, $M_p(\SGd\otimes_\alpha A)=\SGd\otimes_\alpha M_p(A)$ for $\alpha=\min,\max$, so level $p$ over $A$ is level $1$ over $M_p(A)$. Since $\max$-positivity always implies $\min$-positivity, equality of the two operator systems means that every min-positive tensor is max-positive. That is exactly $\RC(G,M_p(A))$ for all $p$.
\end{proof}

\begin{theorem}[Dor-On--Russell {\cite[Thm.~6.4]{DR}}]\label{thm:DR}
A finite graph $G$ is $2$-chordal if and only if $\SG$ is
C$^*$-nuclear. In this case $\SGd$ is also C$^*$-nuclear, and
$\RC(G,M_p(A))$ holds for every unital C$^*$-algebra $A$ and
every $p\ge1$.
\end{theorem}
\begin{proof}
The classification is \cite[Thm.~6.4]{DR}. Finite-dimensional
C$^*$-nuclearity is preserved under duality
\cite[Thm.~4.1]{KavNP}, so the remaining assertions follow from
Lemma~\ref{lem:dict}.
\end{proof}

\Needspace{16\baselineskip}
\subsection{Permanence for a fixed algebra}

\begin{lemma}\label{lem:perm}
Let $A$ be a unital C$^*$-algebra.
\begin{enumerate}[label=(\alph*)]
\item\label{perm:del} If $H$ is an induced subgraph of $G$, then $\RC(G,A)\Rightarrow\RC(H,A)$.
\item\label{perm:blow} $\RC(H,M_m(A))\Rightarrow\RC(H^{(m)},A)$.
\item\label{perm:contr} If $H=G/e$ is obtained by contracting an edge $e$, then $\RC(G,A)\Rightarrow\RC(H,A)$.
\end{enumerate}
Consequently, if $H$ is an induced minor of a clique blow-up of $G$, then $\cA_G\subseteq\cA_H$.
\end{lemma}

\begin{proof}
\ref{perm:del} It suffices to delete one vertex $v$. Extend an $H$-partial matrix $a$ by a zero row and column at $v$ to obtain a $G$-partial matrix $\tilde a$; a positive $B(K)$-completion of $a$ extends by zeros. An $A$-completion $Q$ of $\tilde a+\varepsilon I$ with $Q\ge0$ compresses to an $A$-completion of $a+\varepsilon I$ that is still positive.

\ref{perm:blow} Order the vertices of $H^{(m)}$ by fibers. An $H^{(m)}$-partial matrix over $A$ is the same thing as an $H$-partial matrix over $M_m(A)$:
\begin{itemize}
\item diagonal fibers are cliques, so diagonal blocks are fully specified;
\item blocks between adjacent fibers are fully specified;
\item blocks between non-adjacent fibers are fully unspecified.
\end{itemize}
Completions, positivity and $B(K)$-completability correspond.

\ref{perm:contr} Let $e=\{0,1\}$ and let $v$ be the contracted
vertex. Given an ambiently completable $H$-partial matrix $a$, duplicate
its $v$-row and column on the pattern of $G$: set
\[
\widetilde a_{00}=\widetilde a_{01}
=\widetilde a_{10}=\widetilde a_{11}=a_{vv},
\]
and set $\widetilde a_{ij}=a_{vj}$ for $i\in\{0,1\}$ whenever
$i\sim j$, retaining all other prescribed entries. Duplicating the
corresponding row and column of an ambient completion preserves positivity.
By $\RC(G,A)$ and Lemma~\ref{lem:compactcompletion}, there is an
exact positive completion $Q$ over $A^{\mathcal U}$. Since
\[
(e_0-e_1)^*Q(e_0-e_1)=0,
\]
positivity gives $Q(e_0-e_1)=0$. The two rows and columns coincide.
Deleting vertex $1$ therefore gives a positive completion of $a$ over
$A^{\mathcal U}$, including edges inherited only from vertex $1$.
Another application of Lemma~\ref{lem:compactcompletion} gives
$\RC(H,A)$.

For the final assertion: if $A\in\cA_G$ then $\RC(G,M_q(A))$ holds for all $q$, hence $\RC(G^{(m)},M_q(A))$ by \ref{perm:blow} applied to $M_{mq}(A)$. Then \ref{perm:del} and \ref{perm:contr} give $\RC(H,M_q(A))$ for all $q$, i.e.\ $A\in\cA_H$.
\end{proof}

\subsection{The fixed-algebra consequence of the obstruction arguments}

The positive half of the graph dichotomy follows directly from
Theorem~\ref{thm:DR}. For the converse we use the constructions
of Dor-On and Russell. Their proofs of \cite[Thms.~5.1 and 5.2]{DR}
encode a Riesz interpolation obstruction into a relative completion
problem over a noninjective von Neumann algebra. We explain why the
same constructions apply to a fixed C$^*$-algebra; the block matrices
and the induced-minor models will be used by reference.

\begin{proposition}[Riesz obstruction]\label{prop:riesz}
Let $F\in\{K_{2,3},\,2K_1+P_4\}$ and let $A$ be a unital
C$^*$-algebra. If $\RC(F,M_q(A))$ holds for every $q\ge1$,
then $A$ has the WEP. Consequently $\cA_F\subseteq\WEP$.
\end{proposition}
\begin{proof}
Fix a faithful representation $A\subseteq B(H)$ and a free
ultrafilter $\mathcal U$ on $\mathbb N$. Suppose that
$x'_1,x'_2,y'_1,y'_2,y'_3\in M_p(A)_{sa}$ and
$b\in M_p(B(H))_{sa}$ satisfy $x'_i<b<y'_j$ for every $i,j$.
Choose $\delta>0$ such that
\[
x'_i+\delta1\le b\le y'_j-\delta1,
\]
and put $x_i=x'_i+\delta1/2$ and $y_j=y'_j-\delta1/2$.

Apply the construction in the proof of \cite[Thm.~5.1]{DR}
when $F=K_{2,3}$, and that in the proof of
\cite[Thm.~5.2]{DR} when $F=2K_1+P_4$, to these new bounds.
In either case it produces an ambiently positively completable
$F$-partial matrix $a$ over $M_{2p}(A)$.
The prescribed entries use only the bounds, scalar matrices,
algebraic operations, and positive square roots, so they belong
to $M_{2p}(A)$; the ambient interpolant $b$ is used to establish
ambient completability.

The extraction step in those proofs has the following further
property: an exact positive completion over $M_{2p}(B)$,
where $B$ is any unital C$^*$-algebra containing $A$, gives
$h\in M_p(B)_{sa}$ satisfying
\[
x_i\le h\le y_j\qquad(i=1,2,\ j=1,2,3).
\]
Indeed, this step uses Schur complements of identity blocks,
compression to a corner, and the real part of the missing
$(v,w)$-entry. These operations and inequalities require no
von Neumann algebra hypothesis.

By the assumed relative completion property and
Lemma~\ref{lem:compactcompletion}, $a$ has an exact positive
completion over $M_{2p}(A^{\mathcal U})$. Apply the extraction
step with $B=A^{\mathcal U}$. The resulting $h$ satisfies
\[
x'_i+\frac{\delta}{2}1\le h
\le y'_j-\frac{\delta}{2}1.
\]
A bounded self-adjoint representative of $h$ therefore has a
coordinate in $M_p(A)$ satisfying all the original strict
inequalities. Thus $A$ has the complete $(2,3)$-tight Riesz
interpolation property, and has the WEP by
Theorem~\ref{thm:riesz}. The last assertion follows from
Lemma~\ref{lem:dict}(iii).
\end{proof}

\begin{proposition}[Induced-minor reduction]\label{prop:minors}
For
\[
G\in\{C_k\ (k\ge5),\ \overline{C_6},\ \overline{P_6}\},
\]
the graph $2K_1+P_4$ is an induced minor of a clique blow-up of
$G$. Consequently $\cA_G\subseteq\WEP$.
\end{proposition}
\begin{proof}
For $C_5$, $\overline{C_6}$, and $\overline{P_6}$, use the
induced-minor models in the proofs of
\cite[Thms.~6.1 and 6.2]{DR}. For $k>5$, contract consecutive
edges of $C_k$ to obtain $C_5$. These contractions, followed
by the model for $C_5$, can also be realized in a clique
blow-up of $C_k$ by replacing each contracted vertex with its
connected branch set. Now apply Lemma~\ref{lem:perm} and
Proposition~\ref{prop:riesz}.
\end{proof}

\begin{proposition}\label{prop:K222}
$\cA_{K_{2,2,2}}\subseteq\WEP$.
\end{proposition}
\begin{proof}
By \cite[Thm.~6.3]{DR}, the function system
\[
W_6=\{(a,b,c,x,y,z)\in\C^6:a+b+c=x+y+z\}
\]
is completely order isomorphic to a ucp retract of
$\cS_{K_{2,2,2}}$. Let
\[
W_5=\{(a_1,a_2,b_1,b_2,b_3)\in\C^5:
                  a_1+a_2=b_1+b_2+b_3\},
\]
with its inherited matrix ordering and order unit
$(3,3,2,2,2)$. The maps
\[
\begin{aligned}
\iota(a_1,a_2,b_1,b_2,b_3)&=(a_1,a_2,0,b_1,b_2,b_3),\\
\pi(a,b,c,x,y,z)&=(a,b+c,x,y,z)
\end{aligned}
\]
are restrictions of completely positive maps between diagonal
C$^*$-algebras and satisfy $\pi\iota=\id_{W_5}$. Thus $W_5$
is a cp retract of $W_6$. By duality,
$W_5^d$ is a cp retract of $\cS_{K_{2,2,2}}^d$.

Writing $J=\Span\{(1,1,-1,-1,-1)\}\subseteq\C^5$, we have
$W_5=J^\perp$ and hence $W_5^d\cong\C^5/J$ as matrix-ordered
spaces. Kavruk's WEP characterization
\cite[Thm.~0.1]{KavRiesz} gives $\Cl(W_5^d)=\WEP$.
Lemma~\ref{lem:retract} proves the assertion.
\end{proof}

\subsection{The dual dichotomy}

\begin{theorem}[Dual graph dichotomy]\label{thm:dichotomy}
Let $G$ be a finite graph. If $G$ is $2$-chordal, then
$\Cl(\SGd)$ contains every unital C$^*$-algebra. Otherwise
$\Cl(\SGd)=\WEP$.
\end{theorem}
\begin{proof}
The $2$-chordal case is Theorem~\ref{thm:DR}. For every graph,
Proposition~\ref{prop:WEPcompletion} and the dictionary give
$\WEP\subseteq\cA_G$.

If $G$ is not $2$-chordal, it contains one of McCullough's
forbidden graphs $F$ as an induced subgraph. The fixed-algebra
permanence lemma gives $\cA_G\subseteq\cA_F$.
Propositions~\ref{prop:riesz}, \ref{prop:minors}, and
\ref{prop:K222} give $\cA_F\subseteq\WEP$ in every case.
\end{proof}

\subsection{The commutant transference principle}

We now pass from WEP characterization by the dual system to nuclearity
detection by the original system. The argument combines the standard
commutant-extension technique known as ``The Trick''
\cite[Proposition 3.6.5]{BO} with the approximate matrix-factorization argument in the
proof of \cite[Lemma~2.9]{SinclairCP}. Kavruk’s proofs of Theorems 0.3 and 0.5 in \cite{KavNP} apply this argument to specific test systems; we isolate it as a general principle valid for every finite-dimensional exact operator system.

\begin{proposition}[Commutant transference]\label{prop:commutant}
Let $X$ be a finite-dimensional exact operator system, let $A$
be a unital C$^*$-algebra, and let $\pi:A\to B(H)$ be a unital
$*$-representation. If
\[
X\otimes_{\min}A=X\otimes_{\max}A,
\]
then, writing $N=\pi(A)'$, we have
\[
X^d\otimes_{\min}N=X^d\otimes_{\max}N.
\]
Both equalities mean that the canonical identity is a complete
order isomorphism.
\end{proposition}

\begin{proof}
Fix a concrete realization $X\subseteq B(K)$ and write
$\iota:X\to B(K)$ for the inclusion. By exactness and the
extension and perturbation argument in the proof of
\cite[Lemma~2.9]{SinclairCP}, there are ucp maps
\[
\alpha_j:X\longrightarrow M_{n_j},
\qquad
\gamma_j:M_{n_j}\longrightarrow B(K)
\]
such that
\[
\|\gamma_j\alpha_j-\iota\|\longrightarrow0.
\]
Indeed, the matricial approximation characterization of exactness
supplies ucp bijections from $X$ onto
matrix subsystems whose inverses have cb-norm tending to one.
Extend these inverses into $B(K)$ and perturb the extensions
to ucp maps.

Fix $p\ge1$, put $\pi_p(a)=I_p\otimes\pi(a)$, and let
$\phi:X\to M_p(N)$ be ucp. Since $\phi(X)$ commutes with
$\pi_p(A)$, the product map
\[
F:X\otimes_{\max}A\longrightarrow B(H^{\oplus p}),
\qquad
F(x\otimes a)=\phi(x)\pi_p(a),
\]
is ucp. By the assumed tensor equality and injectivity of
$\min$, we may regard its domain as an operator subsystem
of $B(K)\otimes_{\min}A$. Arveson's theorem gives a ucp
extension
\[
\widetilde F:B(K)\otimes_{\min}A
\longrightarrow B(H^{\oplus p}).
\]
Its restriction to $1\otimes A$ is the $*$-representation
$\pi_p$, so $1\otimes A$ lies in its multiplicative domain.
Consequently
\[
\Psi(b):=\widetilde F(b\otimes1)
\]
commutes with $\pi_p(A)$ for every $b\in B(K)$. Thus
$\Psi:B(K)\to M_p(N)$ is a ucp extension of $\phi$.

Set $\beta_j=\Psi\gamma_j$. Then $\beta_j:M_{n_j}\to M_p(N)$
is ucp and
\[
\|\beta_j\alpha_j-\phi\|
\le \|\gamma_j\alpha_j-\iota\|\longrightarrow0.
\]
We now translate these factorizations into positive tensors.
For a map $\theta:X\to M_p(N)$, write $t_\theta$ for its
corresponding tensor in $X^d\otimes M_p(N)$. Complete
positivity of $\beta_j$ gives
\[
t_{\beta_j}\in
\bigl(M_{n_j}^d\otimes_{\min}M_p(N)\bigr)^+
=
\bigl(M_{n_j}^d\otimes_{\max}M_p(N)\bigr)^+.
\]
The dual map $\alpha_j^d:M_{n_j}^d\to X^d$ is completely
positive. Functoriality of $\max$ therefore gives
\[
t_{\beta_j\alpha_j}
=(\alpha_j^d\otimes\mathrm{id})(t_{\beta_j})
\in
\bigl(X^d\otimes_{\max}M_p(N)\bigr)^+.
\]
Since $X$ is finite-dimensional, norm convergence of the maps
implies convergence of their tensors in the maximal tensor
norm. Closedness of the positive cone yields
\[
t_\phi\in
\bigl(X^d\otimes_{\max}M_p(N)\bigr)^+.
\]

The same conclusion holds for every cp map
$\phi:X\to M_p(N)$. To see this, choose a state $\omega$ on
$X$ and, for $\eta>0$, set
\[
\phi_\eta=\phi+\eta\omega(\cdot)1,
\qquad h_\eta=\phi_\eta(1).
\]
The map $h_\eta^{-1/2}\phi_\eta(\cdot)h_\eta^{-1/2}$ is ucp.
Apply the preceding argument and conjugate back by
$h_\eta^{1/2}$ to obtain maximal positivity of $t_{\phi_\eta}$.
Letting $\eta\downarrow0$ gives maximal positivity of
$t_\phi$.

Under the canonical correspondence
\[
\bigl(X^d\otimes_{\min}M_p(N)\bigr)^+
\cong \mathrm{CP}(X,M_p(N)),
\]
we have therefore proved inclusion of the minimal positive
cone in the maximal positive cone. The reverse inclusion
always holds. Since $p$ was arbitrary, the equality is a
complete order equality.
\end{proof}

\begin{corollary}\label{cor:commutant-detection}
Let $X$ be a finite-dimensional operator system.
If $X^d$ characterizes the WEP, then $X$ detects nuclearity.
\end{corollary}

\begin{proof}
We note that exactness
is automatic: $B(H)\in\Cl(X^d)$ forces $X^d$ to have the LP, so
$X=X^{dd}$ is exact by \cite[Thm.~6.6]{Kav14}. 
Suppose $X\otimes_{\min}A=X\otimes_{\max}A$, and let
$\pi:A\to B(H)$ be the universal representation.
Proposition~\ref{prop:commutant} gives
\[
X^d\otimes_{\min}\pi(A)'
=
X^d\otimes_{\max}\pi(A)'.
\]
Since $X^d$ characterizes the WEP, the von Neumann algebra
$\pi(A)'$ has the WEP and hence is injective. Injectivity
passes to its commutant, so
$\pi(A)''\cong A^{**}$ is injective. Thus $A$ is nuclear
\cite{BO}. Conversely, every nuclear unital C$^*$-algebra
$A$ satisfies $X\otimes_{\min}A=X\otimes_{\max}A$.
\end{proof}

\begin{remark}
    The converse of the corollary fails. Harris's three-dimensional nuclearity detector \cite[Thm.~4.2]{Harris} is not exact, so its dual lacks the LP and cannot characterize WEP. This answers \cite[Problem~4.3]{Harris} negatively.
\end{remark}

\subsection{Nuclearity detection and the LP}\label{sec:nuclearity}

\begin{theorem}[Full graph dichotomy]\label{thm:nuclearity}
For a finite simple graph $G$,
\begin{enumerate}[label=(\roman*)]
\item if $G$ is $2$-chordal, both $\SG$ and $\SGd$ are C$^*$-nuclear;
\item otherwise, $\Cl(\SG)=\Nuc$ and $\Cl(\SGd)=\WEP$.
\end{enumerate}
\end{theorem}
\begin{proof}
The first assertion follows from Theorem~\ref{thm:DR}. In the second
case, Theorem~\ref{thm:dichotomy} says that $\SGd$ characterizes the
WEP. Since $\SG\subseteq M_n$ is exact,
Corollary~\ref{cor:commutant-detection} shows that $\SG$ detects
nuclearity.
\end{proof}

The graph dichotomy gives the lifting and dual-exactness classification through the equivalences in Section~\ref{sec:prelim}.

\begin{corollary}[Lifting property]\label{cor:LP}
For a graph $G$ on $n$ vertices, the following are equivalent:
\begin{enumerate}[label=(\roman*)]
\item $G$ is $2$-chordal;
\item $\SG$ is C$^*$-nuclear;
\item $\SG$ has the LP;
\item $\SG$ is CP-stable;
\item $M_n/J_G\cong\SGd$ is exact.
\end{enumerate}
\end{corollary}
\begin{proof}
The equivalence of (i) and (ii) is the graph classification.
C$^*$-nuclearity implies LP by \ref{K:LLP}. Conversely, if $G$ is
not $2$-chordal, Theorem~\ref{thm:nuclearity} and nonnuclearity of
$B(\ell^2)$ give
$\SG\omin B(\ell^2)\ne\SG\omax B(\ell^2)$, so $\SG$ fails LP.
The remaining equivalences are Theorem~\ref{thm:cpstable} and
\ref{K:dual}.
\end{proof}


\section{Cayley transference and polygonal systems}\label{sec:transference}

\subsection{The transference theorem}

Let $\Gamma$ be a finite group and $C=C^{-1}\subseteq\Gamma\setminus\{e\}$. The Cayley graph $G=\Cay(\Gamma,C)$ has vertex set $\Gamma$, with $g\sim h$ iff $g^{-1}h\in C$. We index $M_\Gamma$ by $\Gamma$. Let $\lambda$ be the left regular representation, $\tau$ the canonical trace on $C^*(\Gamma)$ ($\tau(\lambda_s)=\delta_{s,e}$), and
\[
\cS_C(\Gamma):=\Span\{\lambda_c:c\in C\cup\{e\}\}\subseteq C^*(\Gamma).
\]

\begin{theorem}[Cayley transference]\label{thm:transference}
\leavevmode
\begin{enumerate}[label=(\roman*)]
\item $\cS_C(\Gamma)$ is a ucp retract of $\SG$.
\item $\SG$ is a ucp retract of $M_\Gamma(\cS_C(\Gamma))=M_\Gamma\omin\cS_C(\Gamma)$.
\end{enumerate}
Consequently
\[
\Cl(\SG)=\Cl(\cS_C(\Gamma)),\qquad \cA_G=\Cl(\SGd)=\Cl(\cS_C(\Gamma)^d),
\]
and $\SG$ has the LP iff $\cS_C(\Gamma)$ does.
\end{theorem}

\begin{proof}
(i) For $c\in\Gamma$ put $R_c=\sum_{g}E_{g,gc}\in M_\Gamma$. Then $R_cR_d=R_{cd}$ and $R_c^*=R_{c^{-1}}$, so $c\mapsto R_c$ is a unitary representation, equivalent to the regular one, and $\theta:C^*(\Gamma)\to M_\Gamma$, $\lambda_c\mapsto R_c$, is an injective $*$-homomorphism. Since $g^{-1}(gc)=c$, we have $R_c\in\SG$ for $c\in C\cup\{e\}$, so $\theta$ restricts to a unital complete order embedding $\cS_C(\Gamma)\to\SG$.

The left translations $L_k=\sum_gE_{kg,g}$ commute with every $R_c$, and $\{L_k\}'=\theta(C^*(\Gamma))$. Hence $\mathbb E(x)=\frac1{|\Gamma|}\sum_kL_kxL_k^*$ is a ucp projection onto $\theta(C^*(\Gamma))$. For $g^{-1}h=c$,
\[
\mathbb E(E_{g,h})=\frac1{|\Gamma|}\sum_kE_{kg,kh}=\frac1{|\Gamma|}\sum_mE_{m,mc}=\frac{1}{|\Gamma|}R_c ,
\]
so $\mathbb E(\SG)\subseteq\theta(\cS_C(\Gamma))$, and $\theta^{-1}\circ\mathbb E|_{\SG}$ is a ucp left inverse of $\theta$.

(ii) Let $W=\sum_gE_{g,g}\otimes\lambda_{g^{-1}}\in M_\Gamma\otimes C^*(\Gamma)$, a unitary, and $\varphi(x)=W(x\otimes1)W^*$. Then $\varphi(E_{g,h})=E_{g,h}\otimes\lambda_{g^{-1}h}$. So $\varphi$ is an injective unital $*$-homomorphism mapping $\SG$ into $M_\Gamma\otimes\cS_C(\Gamma)$, hence a unital complete order embedding $\SG\to M_\Gamma\omin\cS_C(\Gamma)$.

Let $\psi(y)=(\id\otimes\tau)(W^*yW)$, which is ucp. Then
\[
\psi(E_{g,h}\otimes\lambda_s)=\tau(\lambda_g\lambda_s\lambda_{h^{-1}})\,E_{g,h}=\delta_{s,\,g^{-1}h}\,E_{g,h}.
\]
Hence $\psi(M_\Gamma\otimes\cS_C(\Gamma))\subseteq\SG$ and $\psi\varphi=\id$.

For the consequences, Lemma~\ref{lem:retract} give $\Cl(\cS_C(\Gamma))\supseteq\Cl(\SG)\supseteq\Cl(M_\Gamma(\cS_C(\Gamma)))=\Cl(\cS_C(\Gamma))$, and likewise for duals. For the LP assertion, test the equality $\Cl(\SG)=\Cl(\cS_C(\Gamma))$ at $B(\ell^2)$ and apply \ref{K:LLP}.
\end{proof}

The amplification and retraction mechanism also appears in the
teleportation and super-dense coding constructions of Gao, Harris,
and Junge \cite[Thm.~2.5 and Cor.~2.6]{GHJ}. Here the maps preserve
the specified Cayley supports, giving retractions of the finite-dimensional
systems and the corresponding dual comparisons.

\begin{corollary}\label{cor:groupdichotomy}
Let $\Gamma$ be finite and $C=C^{-1}\subseteq\Gamma\setminus\{e\}$. If $\Cay(\Gamma,C)$ is $2$-chordal, then $\cS_C(\Gamma)$ and $\cS_C(\Gamma)^d$ are C$^*$-nuclear. Otherwise $\cS_C(\Gamma)$ detects nuclearity, its dual $\cS_C(\Gamma)^d$ characterizes the WEP, and $\cS_C(\Gamma)$ fails the LP.
\end{corollary}
\begin{proof}
Combine Theorems~\ref{thm:transference} and~\ref{thm:nuclearity} with Corollary~\ref{cor:LP}.
\end{proof}

For abelian $\Gamma$, Fourier transform identifies the group system
with the span of the corresponding characters in $C(\widehat\Gamma)$,
with its inherited matrix ordering. For cyclic groups this is the
usual diagonalization of circulant matrices.

\subsection{Polygonal test systems}\label{sec:3dim}

For $n\ge3$, let $\mu_n$ be the $n$-th roots of unity and let
$z\in C(\mu_n)$ be the coordinate function. Put
\[
\cP_n=\Span\{1,z,\bar z\}\subseteq C(\mu_n)\cong\C^n.
\]
Under Fourier transform this is $\cS_{\{\pm1\}}(\Z_n)$, and the
corresponding Cayley graph is $C_n$. Its state space is the regular
$n$-gon. Thus $\cP_n$ has the minimal operator system structure on
the affine function space of that polygon, while $\cP_n^d$ has the
maximal operator system structure on the cone over the polygon.

\begin{theorem}\label{thm:3dim}\label{cor:SWP}
For every $n\ge5$,
\[
\Cl(\cP_n)=\Nuc,\qquad \Cl(\cP_n^d)=\WEP.
\]
Moreover, $\cP_n$ is exact and fails the LP, whereas $\cP_n^d$ has
the LP and is not exact. For $n=3,4$, both $\cP_n$ and $\cP_n^d$
are C$^*$-nuclear. In particular, $\cP_5$ is a three-dimensional
counterexample to the operator-system formulation of the Smith--Ward
problem, with C$^*$-envelope $\C^5$.
\end{theorem}
\begin{proof}
Theorem~\ref{thm:transference} gives
\[
\Cl(\cP_n)=\Cl(\cS_{C_n}),\qquad
\Cl(\cP_n^d)=\Cl(\cS_{C_n}^d).
\]
For $n\ge5$, the cycle $C_n$ is a forbidden induced subgraph for
$2$-chordality. The asserted tensor classes follow from
Theorem~\ref{thm:nuclearity}. As $\cP_n\subseteq\C^n\subseteq M_n$,
it is exact, and hence $\cP_n^d$ has the LP. The failure of LP for
$\cP_n$ follows either from Cayley transference and
Corollary~\ref{cor:LP}, or by testing its nuclearity-detection property
at the nonnuclear algebra $B(\ell^2)$. Duality then shows that
$\cP_n^d$ is not exact.

Finally, $C_3$ and $C_4$ are $2$-chordal. Apply the same transference
equalities and the positive half of Theorem~\ref{thm:nuclearity}.
Each vertex of the pentagon is exposed by a real affine function, so
every point of $\mu_5$ belongs to the Shilov boundary of $\cP_5$.
Hence its C$^*$-envelope is $\C^5$. The Smith--Ward conclusion is
\cite[Thm.~11.5]{Kav14}.
\end{proof}

By Theorem~\ref{thm:cpstable}, every $\cP_n$ with $n\ge5$ fails
CP-stability. For the pentagon, Section~\ref{sec:uniformgap} gives
the explicit matrix-target obstruction and its nonliftable quotient maps.

\begin{remark}
    The Cayley graph of $S_3$ with the three transpositions is $K_{3,3}$.
    Thus the four-dimensional group system $\Span\{1,(12),(13),(23)\}\subseteq C^*(S_3)$ detects nuclearity, fails LP, and has a dual characterizing WEP. This illustrates that the transference theorem applies beyond commutative group algebras.
\end{remark}

\end{document}